\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The limit of formalized alternation-trading proofs for SAT on one-tape machines is a computable real, with certificates on both sides},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cst}{c^{*}_{d}}
\newcommand{\cstair}{c^{*}_{\mathrm{stair}}}
\newcommand{\Kmax}{K_{\max}}
\newcommand{\Vmax}{V_{\max}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\SC}{\mathrm{SC}}
\newcommand{\TC}{\mathrm{TC}}
\newcommand{\Climb}{\mathrm{Climb}}
\newcommand{\prep}{\mathrm{prep}}
\newcommand{\DTIME}{\mathrm{DTIME}}
\newcommand{\DTISP}{\mathrm{DTISP}}
\newcommand{\SAT}{\mathrm{SAT}}
\newcommand{\dom}{\sqsubseteq}

\title{The limit of formalized alternation-trading proofs for SAT on one-tape machines is a computable real, with certificates on both sides}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Williams (2013) proved time lower bounds $n^{c}$ for SAT on machines with one $d$-dimensional tape by alternation-trading proofs, and conjectured that his exponent is the limit of the method. A Lean formalization by PastaPastaPasta reports proofs above that exponent, defines the threshold $c^{*}_{d}$ as the supremum of the exponents with a proof, encloses it to within $10^{-3}$ for $d=1,2,3$, and conjectures that it equals a value defined by a ``staircase'' recursion. Relative to three statements of that formalization, we give a procedure that, at every exponent $c$ with $1<c<\sqrt{1+1/d}$ other than $c^{*}_{d}$, halts and decides whether $c$ lies below or above $c^{*}_{d}$, with a certificate: derivations at all exponents below $c$, or a potential function at $c$. Hence $c^{*}_{d}$ is a computable real for every $d\ge 1$. For $d=1,2,3$, certificates enclose $c^{*}_{d}$ in intervals of width at most $10^{-14}$ that lie above the staircase value, so the conjecture fails.
\end{abstract}

\section{Introduction}

An alternation-trading proof is a finite chain of inclusions between complexity classes, built from a fixed list of rules: speedups, which add quantifiers and shorten the computation, and slowdowns, which remove a quantifier at the price of the exponent $c$ of the assumption being refuted. Williams~\cite[Section~7]{W13} applied such proofs to machines with a read-only random-access input, a read-write random-access store of $n^{o(1)}$ bits and one $d$-dimensional tape with sequential access. Writing $\DTIME_d[n^{c}]$ for time $n^{c}$ on these machines, he proved $\SAT\notin\DTIME_d[n^{c}]$ for all $c<r_d$, where $r_d$ is a root of an explicit quintic and $r_1\approx 1.3009$, $r_2\approx 1.1888$, $r_3\approx 1.1373$ \cite[Theorem~7.5]{W13}; he conjectured that this bound is optimal for alternation-trading proofs \cite[p.~A:35]{W13}, and stated, with a proof sketch, that no alternation-trading proof gives $\SAT\notin\DTIME_d[n^{c}]$ for $c\ge 1+1/(d+1)$ \cite[Theorem~7.9]{W13}. In the related setting of time--space bounds $\DTISP(n^{c},n^{\epsilon})$, Buss and Williams~\cite{BW15} proved Williams's conjecture that $c=2\cos(\pi/7)$ is optimal in the case $\epsilon=0$.

In November 2026 a manuscript with a Lean~4 library~\cite{P} formalized the one-tape calculus. In its formal system a \emph{strict normal-form proof} at exponent $c$ in dimension $d$ is a finite list of lines leading from $\DTIME_d[n^{a}]$ to $\DTIME_d[n^{a'}]$ with $1\le a'<a$, each line obtained from the previous one by a formal rule \cite[Definition~1]{P}, and the \emph{threshold} is
\[\cst=\sup\{c:\ \text{a strict normal-form proof exists at exponent $c$ in dimension $d$}\}\]
\cite[Corollary~6]{P}. The manuscript reports such proofs at $c=1.30921174$, $1.1915968$ and $1.1386523$ for $d=1,2,3$, which is above $r_d$ \cite[Theorem~2]{P}; it reports that no such proof exists when $c\ge1$ and $c^{2}\ge 1+1/d$ \cite[Theorem~5]{P}, nor when $c\ge 1.3094$, $1.192$, $1.1392$ for $d=1,2,3$ \cite[Theorem~4]{P}; it states that the exact values of $\cst$ are open \cite[Section~7.1]{P}; and it conjectures that $\cst=\cstair(d)$ for $d=1,2,3$, where $\cstair(d)$ is defined by an explicit ``staircase'' recursion \cite[Definition~13, Conjecture~14]{P}, recalled in Section~\ref{sec:three}.

A \emph{line} of the calculus is a class $(\mathcal{Q}_1 n^{g_1})^{o_1}\cdots(\mathcal{Q}_m n^{g_m})^{o_m}K$: $m$ alternating quantifier blocks $\mathcal{Q}_i\in\{\exists,\forall\}$, block $i$ guessing $n^{g_i}$ bits and passing $n^{o_i}$ bits to the next stage, followed by a deterministic kernel $K=\DTIME_d[n^{a}]$ or $K=\DTISP[n^{a},n^{e}]$ (time $n^{a}$, space $n^{e}$); only the exponents are recorded \cite[Section~2]{P}. For example, the formal version of \cite[Lemma~7.1]{W13} turns the line $\DTIME_d[n^{a}]$ into $(\mathcal{Q}\,n^{a-s})^{\max(a-s,1)}\DTISP[n^{a},n^{ds}]$ for $0<s\le a$, and the formal version of \cite[Lemma~7.2]{W13} removes the innermost block of a line and replaces the kernel by $\DTIME_d[n^{c\mu}]$, where $\mu$ is the largest of the guess and output exponents of that block, the time exponent of the kernel and the input exponent of the remaining blocks; this is the rule in which the assumed exponent $c$ enters. The threshold is a property of this proof system: it bounds what the calculus can prove, not the complexity of SAT.

The manuscript~\cite{P} is not peer-reviewed, and its Lean library was not re-run for this note. Every result below is proved relative to three statements quoted from it, Statements A, B and C of Section~\ref{sec:calc}: Statement~A says that certain reusable pieces of proofs compose, Statement~B that a potential function with a stated property excludes proofs, and Statement~C is the bound $\cst\le\sqrt{1+1/d}$. Throughout, $d\ge1$ is an integer and
\[I_d=\{c\in\mathbb{R}:\ 1<c<\sqrt{1+1/d}\}.\]
Section~\ref{sec:sweep} defines, for $c\in I_d$, a procedure called a \emph{sweep at $c$}. A sweep processes a strictly increasing sequence of real numbers, its \emph{events}, and at an event it may end with the verdict \emph{refute} or the verdict \emph{stop}.

\begin{theorem}\label{thm:main}
Assume Statements A, B and C. Let $d\ge1$ and $c\in I_d$. The following hold for every sweep at $c$ in dimension $d$ (Definition~\ref{def:sweep}).
\begin{enumerate}[(a)]
\item If $c<\cst$, the sweep refutes after finitely many events.
\item If $c>\cst$, the sweep stops after finitely many events.
\item If the sweep refutes, then for every $c'$ with $1<c'<c$ there is a derivation at $c'$ (Definition~\ref{def:deriv}) of a node $(\kappa,V)$ with $c'V<\kappa$. Hence a strict normal-form proof exists at every such $c'$, and $c\le\cst$.
\item If the sweep stops, the level data read off its links (Lemma~\ref{lem:stop}) satisfy the hypothesis of Statement~B at $c$. Hence for every $c''\ge c$ no strict normal-form proof exists at exponent $c''$, and $c\ge\cst$.
\end{enumerate}
Consequently every sweep at an exponent $c\in I_d$ with $c\ne\cst$ halts, and $\cst=\sup\{c\in I_d:\ \text{a sweep at $c$ refutes}\}$.
\end{theorem}

\begin{corollary}\label{cor:comp}
Assume Statements A, B and C, and let $d\ge1$.
\begin{enumerate}[(a)]
\item $\cst$ is a computable real number, and $1<\cst\le\sqrt{1+1/d}$.
\item For every $c'$ with $1<c'<\cst$ a strict normal-form proof exists at exponent $c'$.
\end{enumerate}
\end{corollary}

Part~(b) shows that the exponents $c>1$ that have a proof form an interval; \cite{P} remarks after its Corollary~6 that it does not prove this.

\begin{theorem}\label{thm:three}
Assume Statements A and B. For $d=1,2,3$ the threshold satisfies
\begin{align*}
1.3092117447203841&\le c^{*}_{1}\le 1.30921174472038411,\\
1.19159683545304&\le c^{*}_{2}\le 1.191596835453045,\\
1.1386523900008711934&\le c^{*}_{3}\le 1.138652390000881,
\end{align*}
intervals of width $10^{-17}$, $5\cdot10^{-15}$ and $9.8066\cdot10^{-15}$. Moreover, the staircase recursion of \cite[Section~7.2]{P} refutes at no $c$ in $[s_d,\,1+1/d]$, where $s_1=1.3092117447$, $s_2=1.19159683545303$ and $s_3=1.1386523900008711933$. Hence $\cstair(d)\le s_d<\cst$, with $c^{*}_{1}-\cstair(1)\ge 2.03841\cdot10^{-11}$, $c^{*}_{2}-\cstair(2)\ge10^{-14}$ and $c^{*}_{3}-\cstair(3)\ge10^{-19}$, and Conjecture~14 of \cite{P} fails for each of $d=1,2,3$.
\end{theorem}

\paragraph{Scope.} All three results concern the formal calculus of \cite{P} (strict normal-form proofs in the sense of its Definition~1) for integer $d\ge1$, and are proved relative to Statements A, B, C, which are quoted and not re-verified here. Theorem~\ref{thm:main} holds for every $c$ with $1<c<\sqrt{1+1/d}$; at $c=\cst$ a sweep may run forever, and no bound on the number of events is proved. The enclosures of Theorem~\ref{thm:three} hold for $d=1,2,3$ only and rest on the computations described at the end of the note. The results do not give lower bounds for SAT: by \cite[Corollary~15]{P}, a proof at exponent $c$ yields $\SAT\notin\DTIME_d[n^{c'}]$ for $c'<c$ only under lemmas of \cite{W13} that \cite{P} lists as assumptions, and nothing here bounds arguments outside the calculus.

\paragraph{Idea of the proof.} A proof near the threshold is assembled from reusable pieces, the \emph{claims} of \cite{P}. We index the pieces we need by pairs of numbers, called nodes $(\kappa,V)$: a node stands for a piece that, at every scale $B\ge1$, removes an innermost quantifier block over a kernel of time exponent up to $\kappa B$ and leaves a kernel of time exponent at most $c\max(p,VB)$, where $p$ is the input exponent of the remaining blocks (Section~\ref{sec:calc}). So $\kappa$ measures what a piece can absorb and $V$ what it costs, and a node with $cV<\kappa$ closes a proof (Lemma~\ref{lem:chain}(iv)). A \emph{word} is a sequence of nodes with first coordinate at least $c$ (letters) used one after the other; it has an entry point $A(w)$, the least $V$ at which it can be used, and a value $\ell_w(V)$, which, capped at $\Kmax$, is the first coordinate of the node it yields at $V\ge A(w)$. We show, under Statement~A, that a chain of nodes with first coordinate at least $c$ yields, at every $V\ge A(w)$, a new node whose first coordinate is the affine function $\ell_w(V)$ of $V$, capped at $\Kmax$ (Lemma~\ref{lem:chain}). The best first coordinate reachable at each $V$ is then an upper envelope of constants and lines, which a sweep computes from left to right; proofs exist at every smaller exponent once the envelope meets the line $\kappa=cV$. If instead the sweep ends below that line, the corners of the envelope are the levels of a potential function of the kind \cite{P} uses for its ceilings: the inequality ``no chain beats the envelope'' is the hypothesis of the potential argument (Theorem~\ref{thm:dual}). Halting comes from comparing two exponents: multiplying all first coordinates by $c'/c$ maps nodes at $c$ to nodes at $c'$ (Lemma~\ref{lem:closure}), so the set of reachable nodes is monotone in $c$, and a lookahead rule of the sweep removes the one way in which a run below the threshold could continue forever.

\paragraph{Credit and priority.} The formal calculus, the claims $\SC$ and $\TC$ with their composition lemmas, the multi-level potential and its finite test, the staircase recursion, the definition of $\cst$ and Conjecture~14 are due to \cite{P}; the rules being formalized, and the conjecture about $r_d$, are due to Williams \cite[Section~7]{W13}. That proofs exist above $r_d$ in the formal calculus is a result of \cite{P}, not of this note. To our knowledge, the sweep and its halting property, the reading of potential levels from its links, the computability of $\cst$, and the failure of Conjecture~14 of \cite{P} have not been stated before.

\section{The formal calculus and three quoted statements}\label{sec:calc}

In \cite[Section~2]{P} a \emph{line} is a class $(\mathcal{Q}_1 n^{g_1})^{o_1}\cdots(\mathcal{Q}_m n^{g_m})^{o_m}K$ with quantifier blocks $\mathcal{Q}_i\in\{\exists,\forall\}$ and a kernel $K=\DTIME_d[n^{a}]$ or $K=\DTISP[n^{a},n^{e}]$, with real exponents; the formal rules are versions of Lemmas~7.1, 3.3 and~7.2 of \cite{W13}, the last one depending on the exponent $c$. A strict normal-form proof at $c$ in dimension $d$ is a list of lines $M_0,\dots,M_n$, $n\ge1$, each obtained from the previous one by a rule, with $M_0=\DTIME_d[n^{a}]$, $M_n=\DTIME_d[n^{a'}]$, $1\le a'<a$, every line alternating and no line strictly between $M_0$ and $M_n$ without blocks \cite[Definition~1]{P}. We never use the rules directly, only the following three statements.

\paragraph{Claims.} For real $c,d,\kappa,\varepsilon,\alpha,V$, \cite[Definition~7 and Section~4.3]{P} defines two assertions about the calculus at $(c,d)$. In the strict reading of \cite[Section~4.3]{P}, with base scale $B_0=1$ and output $\max$ for a new $\log n$ block, the \emph{S-claim} $\SC(\kappa,\varepsilon,V)$ says: for every scale $B\ge1$ and every line with good blocks whose innermost block has output at most $B$ and whose kernel is $\DTISP[n^{a},n^{e}]$ with $1\le a\le\kappa B$ and $0\le e\le\varepsilon B$ (and two side conditions of the strict reading), the innermost block can be removed by a derivation ending in a kernel $\DTIME_d[n^{a'}]$ with $a'\le c\max(p,VB)$, where $p$ is the input superscript of the remaining blocks. The \emph{T-claim} $\TC(\alpha,V)$ says the same for kernels $\DTIME_d[n^{a}]$ with $1\le a\le\alpha B$. Both depend on $c$ and $d$. Informally, $\SC(\kappa,\varepsilon,V)$ says that a piece of proof absorbs a kernel of time exponent up to $\kappa$ times the scale at a cost of $c$ times $V$ times the scale. Nothing below uses this description: the proofs use only (A1)--(A6), so the reader may treat $\SC$ and $\TC$ as predicates about which only (A1)--(A6) are known. The Lean names below serve only to locate the statements in \cite{P}.

\paragraph{Statement A} (\cite{P}, Lean lemmas \texttt{SC\_pop}, \texttt{TC\_pop}, \texttt{SC\_mono}, \texttt{TC\_of\_SC}, \texttt{SC\_speed} and \texttt{nf\_of\_SC} of the namespace \texttt{HDS}, with \texttt{HY.nf\_of\_nfO\_max} and \texttt{HY.logOK\_max}). Let $c\ge1$ and $d\ge1$ be real; all other letters in (A1)--(A6) denote real numbers.
\begin{enumerate}[({A}1)]
\item $\SC(\kappa,\varepsilon,\max(1,\kappa))$ and $\TC(\alpha,\max(1,\alpha))$ hold for all real $\kappa,\varepsilon,\alpha$.
\item If $\SC(\kappa,\varepsilon,V)$ and $V'\ge V$, then $\SC(\kappa,\varepsilon,V')$.
\item If $\kappa\ge1$, $0<\varepsilon\le1$, $d(\kappa-1)\le\varepsilon$, $\SC(\kappa,\varepsilon,\Omega)$ and $\alpha\ge\kappa$, then $\TC(\alpha,\Omega\alpha/\kappa)$.
\item If $\SC(\kappa',\varepsilon,W)$ and $\TC(\alpha,V_T)$, where $0\le\varepsilon\le1\le u$, $\kappa'=\kappa+\varepsilon-u\ge1$, $c\max(u,W)\le\alpha u$ and $uV_T\ge1$, then $\SC(\kappa,\varepsilon,uV_T)$.
\item If $\kappa>1$, $d(\kappa-1)\le\varepsilon\le1$, $V\ge1$, $cV<\kappa$ and $\SC(\kappa,\varepsilon,V)$, then a strict normal-form proof exists at exponent $c$ in dimension $d$.
\item If $\SC(\kappa,\varepsilon,V)$, $\kappa'\le\kappa$ and $\varepsilon'\le\varepsilon$, then $\SC(\kappa',\varepsilon',V)$.
\end{enumerate}
Item (A6) is immediate from the definition, in which $\kappa$ and $\varepsilon$ occur only as upper bounds on $a$ and $e$. The hypotheses $\varepsilon\le u$ and $\varepsilon\le\kappa'$ of \texttt{SC\_speed} follow from those listed in (A4). The Lean lemmas are stated for a general output $\ell$ of a new $\log n$ block and a base scale $B_0\ge0$; we use them with $\ell=\max$, for which \texttt{HY.LogOK} holds (\texttt{HY.logOK\_max}), and $B_0=1$, so that the further hypothesis $1\le\kappa'B_0$ of \texttt{SC\_speed} is the listed $\kappa'\ge1$. Item (A5) is \texttt{nf\_of\_SC} followed by \texttt{HY.nf\_of\_nfO\_max}, which passes from proofs with output $\max$ to the strict normal-form proofs of \cite[Definition~1]{P}.

\paragraph{Potentials.} Statement~B below is the tool for the upper ends: it turns finitely many numbers, the level data, into a proof that no strict normal-form proof exists, provided a convexity condition holds for the state of every word of levels. We use it as stated, and the reader needs only the definitions in this paragraph. In Section~\ref{sec:pot} the levels are read off the corners of the envelope computed by a sweep (Theorem~\ref{thm:dual}), and Proposition~\ref{prop:finite} reduces the condition over all words to a finite check. \emph{Level data} at $c$ consist of a real $\theta_0$ and finitely many pairs $(P_j,\theta_j)$, $1\le j\le N$; put $P_0=0$ and $v_j=\max(c,P_j)$. A \emph{state} is a quadruple $(A,L,D,m)$ of three reals and an integer $m\ge0$. For a level $p$ put
\[\prep_p(A,L,D,m)=\bigl(\max(v_p,\theta_pA),\ \theta_pA,\ 1/v_p+D/\theta_p,\ m+1\bigr),\]
and for a word $w$ of levels (a finite sequence, first letter outermost) define its state by $\sigma(\emptyset)=(1,0,1,0)$ and $\sigma(p{::}w)=\prep_p(\sigma(w))$. For a state $s=(A,L,D,m)$ let
\[Q_1(s)=\frac{ALd}{A+Ld},\qquad Q_2(s)=\frac{A(1+md)}{AD+md},\qquad Q(s)=\max(Q_1(s),Q_2(s)),\]
and say that $s$ \emph{satisfies the convexity condition} if
\begin{equation}\label{eq:conv}
\min_{0\le j\le N}\max\bigl(P_jb,\ \theta_ja/c\bigr)\ \le\ \max\bigl(Ab,\ Q(s)\,a\bigr)\qquad\text{for all real }a,b\ge0.
\end{equation}
The level data satisfy the \emph{potential hypothesis at $c$} if $1\le\theta_j\le c$ and $P_j\ge0$ for $0\le j\le N$, and $\sigma(w)$ satisfies the convexity condition for every nonempty word $w$.

\paragraph{Statement B} (\cite[Section~5.3]{P}, Lean statements \texttt{HLM.Hyp} and \texttt{HLM.no\_nf\_of}). Let $c_0\ge1$. If some level data satisfy the potential hypothesis at $c_0$, then for every $c\ge c_0$ no strict normal-form proof exists at exponent $c$ in dimension $d$.

\paragraph{Statement C} (\cite[Theorem~5(1)]{P}). If $c\ge1$ and $c^{2}\ge1+1/d$, no strict normal-form proof exists at exponent $c$ in dimension $d$. Consequently $\cst\le\sqrt{1+1/d}$.

\section{Nodes, words and derivations}\label{sec:nodes}

Fix $d\ge1$ and put $\Kmax=1+1/d$ and $\kappa_{\mathrm s}=1+1/(d+1)$. For $c\in I_d$ put $\Vmax=\Kmax/c$. Then
\begin{equation}\label{eq:range}
1<c<\kappa_{\mathrm s}<\Kmax\qquad\text{and}\qquad c<\Vmax<2,
\end{equation}
because $c^{2}<\Kmax$, and $\kappa_{\mathrm s}^{2}\ge\Kmax$ is equivalent to $d^{2}+d\ge1$.

\begin{definition}\label{def:node}
A \emph{node} is a pair $(\kappa,V)$ of reals with $1<\kappa\le\Kmax$ and $V\ge1$. It \emph{holds at $c$} if $\SC(\kappa,d(\kappa-1),V)$ holds at $(c,d)$. Its \emph{angle} at $c$ is $\theta=cV/\kappa$. A \emph{letter} at $c$ is a node with $\kappa\ge c$; its angle satisfies $\theta\le V$. A \emph{word} is a finite sequence $w=(q_0,\dots,q_{m-1})$ of letters, of length $|w|=m\ge0$; we write $(\kappa_i,V_i)$ and $\theta_i$ for the letter $q_i$ and its angle, and $q{::}w$ for $w$ with the letter $q$ put in front. Define
\[A(\emptyset)=D(\emptyset)=1,\qquad A(q{::}w)=\max\bigl(V_q,\theta_qA(w)\bigr),\qquad D(q{::}w)=\frac1{V_q}+\frac{D(w)}{\theta_q},\]
and, for real $V$ and real $\kappa$,
\[\ell_w(V)=\frac{md+V\,D(w)}{1+md},\qquad n_w=1+(m+1)d,\qquad g_w(\kappa)=1+\frac{D(w)\,\kappa}{c\,n_w},\]
and $F_w=c\,n_w/(c\,n_w-D(w))$ if $c\,n_w>D(w)$, $F_w=\infty$ otherwise. For words $s,w$ write $s\dom w$ if $A(s)\le A(w)$, $D(s)\ge D(w)$ and $|s|\le|w|$.
\end{definition}

Five kinds of objects recur below: \emph{nodes} (pairs $(\kappa,V)$), \emph{letters} (nodes with $\kappa\ge c$), \emph{words} (finite sequences of letters), \emph{links} (the letters a sweep creates, Definition~\ref{def:sweep}) and \emph{levels} (the pairs $(P_j,\theta_j)$ of level data, Section~\ref{sec:calc}).

\emph{Example.} Let $d=1$ and $c=13/10$, so that $\Kmax=2$ and $\Vmax=20/13$, and take the letter $q=(13/8,\,13/10)$; it is the first link of every sweep at this $c$ (Section~\ref{sec:sweep}). Its angle is $\theta=(13/10)^{2}/(13/8)=26/25$. The one-letter word $(q)$ has $A=13/10$ and $D=10/13+25/26=45/26$, so $\ell_{(q)}(V)=(1+45V/26)/2$ and $\ell_{(q)}(A)=13/8$, the first coordinate of $q$ itself, below $cA=169/100$. The two-letter word $(q,q)$ has $A=\max\bigl(13/10,\ (26/25)(13/10)\bigr)=169/125$ and $D=10/13+(45/26)/(26/25)=1645/676$, so $\ell_{(q,q)}(A)=(2+1645/500)/3=529/300$, which exceeds $cA=2197/1250$: using $q$ twice reaches the line $\kappa=cV$. (The lookahead rule of Definition~\ref{def:sweep} detects this at event~$0$, and Lemma~\ref{lem:sound} with Corollary~\ref{cor:touch} then gives strict normal-form proofs at every $c'\in(1,13/10)$ under Statement~A; these exponents are below $r_1$.)

For $\kappa\ge0$ we have $g_w(\kappa)>\kappa$ if and only if $\kappa<F_w$; when $F_w$ is finite it is the fixed point of the increasing affine map $g_w$. For $m\ge1$ the function $\ell_w$ is affine and increasing with intercept $md/(1+md)\ge0$, so $\ell_w(V)/V$ is nonincreasing for $V>0$.

\begin{lemma}[Word arithmetic]\label{lem:word}
Let $w=(q_0,\dots,q_{m-1})$ be a word with $m\ge1$.
\begin{enumerate}[(a)]
\item $A(w)=\max_{l<m}V_l\prod_{i<l}\theta_i$ and $D(w)=\sum_{l<m}\bigl(V_l\prod_{i<l}\theta_i\bigr)^{-1}+\bigl(\prod_{i<m}\theta_i\bigr)^{-1}$.
\item $A(w)D(w)\ge1$.
\item If $\tilde w=(\tilde q_0,\dots,\tilde q_{m-1})$ is a word with $\tilde V_i\le V_i$ and $\tilde\theta_i\le\theta_i$ for all $i$, then $A(\tilde w)\le A(w)$ and $D(\tilde w)\ge D(w)$.
\item If $s$ is a nonempty word with $s\dom w$ and $V\ge A(w)$, then $\ell_s(V)\ge\ell_w(V)$. Every word $s$, possibly empty, with $s\dom w$ satisfies $g_s(\kappa)\ge g_w(\kappa)$ for all $\kappa\ge0$. %
\item If every $\theta_i\ge1$, then $A(w)\ge V_i$ for every $i$ and $A(q_0{::}w')\ge A(w')$ for the tail $w'=(q_1,\dots,q_{m-1})$. If moreover every $\theta_i\ge\theta_{\min}>1$ and every $V_i\ge c$, then $A(w)\ge c\,\theta_{\min}^{\,m-1}$; so $A(w)\le\Vmax$ forces $m\le1+\log(\Vmax/c)/\log\theta_{\min}$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Chains give nodes]\label{lem:chain}
Assume Statement~A and let $c\in I_d$.
\begin{enumerate}[(i)]
\item \emph{Start.} For every $V\ge c$ the node $(\kappa_{\mathrm s},V)$ holds at $c$.
\item \emph{Chain.} Let $w$ be a nonempty word whose letters hold at $c$, and let $V\ge A(w)$. Then $\bigl(\min(\ell_w(V),\Kmax),V\bigr)$ is a node and holds at $c$.
\item \emph{Down.} If the node $(\kappa,V)$ holds at $c$ and $1<\kappa'\le\kappa$, the node $(\kappa',V)$ holds at $c$.
\item \emph{Root.} If a node $(\kappa,V)$ with $cV<\kappa$ holds at $c$, a strict normal-form proof exists at exponent $c$ in dimension $d$.
\end{enumerate}
\end{lemma}

\begin{definition}\label{def:deriv}
A \emph{derivation at $c$} is a finite list of nodes in which every entry is (Start) a node $(\kappa_{\mathrm s},V)$ with $V\ge c$; or (Chain) a node $\bigl(\min(\ell_w(V),\Kmax),V\bigr)$, where $w$ is a nonempty word whose letters are earlier entries of the list with first coordinate at least $c$, and $V\ge A(w)$; or (Down) a node $(\kappa',V)$ with $1<\kappa'<\kappa$ for an earlier entry $(\kappa,V)$. A node is \emph{derivable at $c$} if it occurs in a derivation at $c$. The \emph{closure} $\cK_c$ is the least set of nodes that contains the nodes of (Start), is closed under (Chain) and (Down) with letters taken from the set, and contains $(\kappa,V)$ whenever it contains $(\kappa_i,V)$ for a nondecreasing sequence $\kappa_i\to\kappa$.
\end{definition}

\begin{proposition}\label{prop:cert}
Assume Statement~A and let $c\in I_d$. Every node derivable at $c$ holds at $c$. If a node $(\kappa,V)$ with $cV<\kappa$ is derivable at $c$, a strict normal-form proof exists at exponent $c$, and $c\le\cst$.
\end{proposition}

\begin{proof}
The first sentence follows from Lemma~\ref{lem:chain}(i)--(iii) by induction along a derivation, the second from Lemma~\ref{lem:chain}(iv) and the definition of $\cst$.
\end{proof}

The closure $\cK_c$ contains every node derivable at $c$. It may be larger: the limit rule adds the limits of infinite iterations, which the sweep uses, and for which we do not claim that the node holds. The next lemma recovers derivable nodes at every smaller exponent.

\begin{lemma}[Properties of the closure]\label{lem:closure}
Let $c\in I_d$.
\begin{enumerate}[(i)]
\item If $(\kappa,V)\in\cK_c$ and $V'\ge V$, then $(\kappa,V')\in\cK_c$.
\item \emph{Climb step.} Let $(K,V)\in\cK_c$ with $K\ge c$, and let $t$ be a word, possibly empty, whose letters lie in $\cK_c$, with $cA(t)\le K<F_t$. Then $\bigl(\min(F_t,\Kmax),V\bigr)\in\cK_c$.
\item \emph{Transfer.} Let $1<c'<c$. For every $(\kappa,V)\in\cK_c$ and every $\kappa''$ with $1<\kappa''<\kappa$, the node $(\kappa'',V)$ is derivable at $c'$.
\end{enumerate}
\end{lemma}

\begin{corollary}\label{cor:touch}
Assume Statement~A and let $c\in I_d$. If $\cK_c$ contains a node $(\kappa,V)$ with $\kappa\ge cV$, then for every $c'$ with $1<c'<c$ a node $(\kappa'',V)$ with $c'V<\kappa''$ is derivable at $c'$; hence a strict normal-form proof exists at every such $c'$, and $c\le\cst$.
\end{corollary}

\begin{proof}
Since $V\ge1$ we have $1<c'V<cV\le\kappa$. Choose $\kappa''$ with $c'V<\kappa''<\kappa$. By Lemma~\ref{lem:closure}(iii) the node $(\kappa'',V)$ is derivable at $c'$, and Proposition~\ref{prop:cert} gives a proof at $c'$ and $c'\le\cst$. As $c'<c$ was arbitrary, $c\le\cst$.
\end{proof}

The proofs of Lemmas~\ref{lem:word}, \ref{lem:chain} and~\ref{lem:closure} are in Appendix~\ref{app:nodes}.

\section{Potentials read off an envelope}\label{sec:pot}

We use the notation of Statement~B. The first lemma replaces the convexity condition, which quantifies over all $a,b\ge0$, by a condition on one level.

\begin{lemma}\label{lem:one}
Let $c>0$, let level data at $c$ be given, and let $s=(A,L,D,m)$ be a state with $A>0$ and $Q(s)>0$. Then $s$ satisfies the convexity condition \eqref{eq:conv} if and only if some level $j$ has $P_j\le A$ and $\theta_j\le c\,Q(s)$.
\end{lemma}

\begin{proof}
If $P_j\le A$ and $\theta_j\le cQ(s)$, then $\max(P_jb,\theta_ja/c)\le\max(Ab,Q(s)a)$ for all $a,b\ge0$. Conversely, put $b=1$ and $a=A/Q(s)$ in \eqref{eq:conv}: the right-hand side is $A$, so some $j$ has $P_j\le A$ and $\theta_jA/(cQ(s))\le A$.
\end{proof}

In the next theorem, $K$ plays the role of the envelope: condition (K3) says that no chain over the letters reaches above $K$ at its own entry point $A(w)$, and by Lemma~\ref{lem:chain} these chains are what the letters can derive. The last level $(\Vmax,1)$ is not a node; it accounts for the words whose value $A$ reaches $\Vmax$.

\begin{theorem}[From an envelope to a potential]\label{thm:dual}
Let $c\in I_d$. Let $n\ge1$, let $c=V_0<V_1<\dots<V_{n-1}<\Vmax$ and put $V_n=\Vmax$; let $K_0,\dots,K_{n-1}$ be reals such that $\theta_j=cV_j/K_j$ satisfies $1\le\theta_j\le c$ for all $j<n$. Then each $(K_j,V_j)$ is a letter at $c$. Suppose a function $K\colon[c,\Vmax)\to\mathbb{R}$ satisfies
\begin{enumerate}[({K}1)]
\item $K(V)\le cV$ for every $V\in[c,\Vmax)$;
\item $K(V)/V\le K_j/V_j$ for every $j<n$ and every $V\in[V_j,V_{j+1})$;
\item $\ell_w(A(w))\le K(A(w))$ for every nonempty word $w$ over the letters $(K_j,V_j)$, $j<n$, with $A(w)<\Vmax$.
\end{enumerate}
Then the level data $\theta_0$; $(V_1,\theta_1),\dots,(V_{n-1},\theta_{n-1}),(\Vmax,1)$ satisfy the potential hypothesis at $c$. Hence, under Statement~B, for every $c''\ge c$ no strict normal-form proof exists at exponent $c''$, and $\cst\le c$.
\end{theorem}

Condition (K1) follows from (K2), because $K_j/V_j=c/\theta_j\le c$ and the intervals $[V_j,V_{j+1})$ cover $[c,\Vmax)$; we list it because Case~3 of the proof uses it in this form.

The potential hypothesis quantifies over all words. For given rational level data it can be verified by a finite computation, as follows. For states write $s\preceq t$ if $A_s\le A_t$, $L_s\le L_t$, $D_s\ge D_t$ and $m_s\le m_t$, and call a state $(A,L,D,m)$ \emph{done} if $L>0$ and $\theta_0/c\le Q_1(A,L,D,m)$.

\begin{proposition}[Finite test]\label{prop:finite}
Let $c\ge1$ and let level data with $1\le\theta_j\le c$ and $P_j\ge0$ for all $j$ be given. Let $S$ be a finite set of states, each with $A>0$, $L\ge0$ and $D>0$ and each satisfying the convexity condition, such that for every $t\in S\cup\{\sigma(\emptyset)\}$ and every level $p$ the state $\prep_p(t)$ is done or satisfies $s\preceq\prep_p(t)$ for some $s\in S$. Then the level data satisfy the potential hypothesis at $c$.
\end{proposition}

This is the soundness statement of the finite test of \cite[Section~5.4, Theorem~12]{P}, in a semantic form: as in \cite{P}, the members of $S$ need not be states of words, which allows a program to round them (downward in $A$ and $L$, upward in $D$); the difference is that the convexity condition of a member is required exactly, and decided by Lemma~\ref{lem:one}, instead of through an interval certificate. We include the short proof so that the upper ends of Theorem~\ref{thm:three} depend on \cite{P} only through Statement~B. Theorem~\ref{thm:dual} and Proposition~\ref{prop:finite} are proved in Appendix~\ref{app:pot}.

\section{The sweep}\label{sec:sweep}

Fix $d\ge1$ and $c\in I_d$, and put $K_0=c/(c-1/(d+1))$, which is $F_\emptyset$. One checks from \eqref{eq:range} that $\kappa_{\mathrm s}<K_0<\Kmax$ and $K_0>\Vmax$; the last inequality is equivalent to $(dc-1)(c-1)>0$.

\paragraph{What a sweep does.} A sweep computes, from left to right in $V$, an upper envelope $E(V)$ of the first coordinates of the nodes of the closure $\cK_c$ (Lemma~\ref{lem:env}). It keeps a finite set of \emph{links}, letters that it has shown to lie in $\cK_c$ (Lemma~\ref{lem:sound}), and a family of words over them. Between two events the envelope is the maximum of a constant, the current value $\bar K_k$, and the lines $\ell_s(V)$ of the words already usable ($A(s)\le e_k$). An event is a value of $V$ at which the envelope may jump: either a new word becomes usable ($V_{\mathrm f}$, the least entry point $A(s)$ above the last event), or the envelope reaches the height $cA(t)$ from which a word $t$ can be used in the climb step of Lemma~\ref{lem:closure}(ii) to raise the first coordinate to $F_t$ ($V_{\mathrm c}$). At an event the sweep raises $\bar K$ to the best value there, climbs to the resulting fixed point, and records the new corner as a link if $\bar K$ rose and the corner's angle is smaller than those of all links so far. It refutes when $\bar K$ reaches the line $\kappa=cV$ (then proofs exist below $c$, by Lemma~\ref{lem:sound} and Corollary~\ref{cor:touch}), and stops when no further event lies below $\Vmax$ (then the envelope gives a potential, by Lemma~\ref{lem:stop} and Theorem~\ref{thm:dual}). The lookahead rule refutes as soon as a word over the current links reaches the line at its own entry point; without it, a run below the threshold could create infinitely many links whose values accumulate below $\Vmax$ (step~3 of the proof of Lemma~\ref{lem:inf}). The example after Definition~\ref{def:node} shows a sweep that refutes by this rule at event~$0$.

\begin{definition}\label{def:family}
A \emph{link set} is a finite set $\mathcal{L}$ of letters at $c$ with values $V\ge c$ and angles $\theta>1$. Let $W(\mathcal{L})$ be the set of nonempty words $w$ over $\mathcal{L}$ with $A(w)\le\Vmax$; it is finite by Lemma~\ref{lem:word}(e). A \emph{state family} for $\mathcal{L}$ is a set $\Sigma\subseteq W(\mathcal{L})$ such that every $w\in W(\mathcal{L})$ has some $s\in\Sigma$ with $s\dom w$. For a state family $\Sigma$ and $K\in[c,\Kmax]$, define $\Climb_\Sigma(K)$ as the final value of the sequence $K^{(0)}=K$,
\[K^{(i+1)}=\max\Bigl(K^{(i)},\ \max\bigl\{\min(F_t,\Kmax):\ t\in\Sigma\cup\{\emptyset\},\ cA(t)\le K^{(i)}\bigr\}\Bigr),\]
which is nondecreasing, takes values in a finite set and is therefore eventually constant.
\end{definition}

The family $\Sigma=W(\mathcal{L})$ is always allowed; an implementation may keep a smaller family, for example the members of $W(\mathcal{L})$ that are minimal for $\dom$.

\begin{definition}[Sweep]\label{def:sweep}
A \emph{sweep at $c$} produces events $e_0<e_1<\cdots$ in $[c,\Vmax)$ and, after event $k$, a constant $\bar K_k$, a link set $\mathcal{L}_k$ and a state family $\Sigma_k$ for $\mathcal{L}_k$, by the following rules.

\emph{Event $0$.} $e_0=c$ and $\bar K_0=K_0$. If $K_0\ge c^{2}$, the sweep \emph{refutes}. Otherwise $\mathcal{L}_0=\{(K_0,c)\}$, $\Sigma_0$ is a state family for $\mathcal{L}_0$, chosen freely, and the lookahead rule below is applied.

\emph{Event $k+1$.} For $V\ge e_k$ let
\[E_k(V)=\max\Bigl(\bar K_k,\ \max\{\ell_s(V):\ s\in\Sigma_k,\ A(s)\le e_k\}\Bigr).\]
Let $V_{\mathrm f}$ be the least $A(s)$ with $s\in\Sigma_k$ and $A(s)>e_k$, if there is one. Let $T$ be the least number $cA(t)$ with $t\in\Sigma_k$, $E_k(e_k)<cA(t)\le\Kmax$ and $F_t>cA(t)$, if there is one, and then let $V_{\mathrm c}$ be the least $V>e_k$ with $E_k(V)=T$. Let $e_{k+1}$ be the smaller of $V_{\mathrm f}$ and $V_{\mathrm c}$ (the one that exists, if only one does). If neither exists, or if $e_{k+1}\ge\Vmax$, the sweep \emph{stops}. Otherwise put
\[K'=\min\Bigl(\Kmax,\ \max\bigl(\bar K_k,\ \max\{\ell_s(e_{k+1}):\ s\in\Sigma_k,\ A(s)\le e_{k+1}\}\bigr)\Bigr),\qquad \bar K_{k+1}=\Climb_{\Sigma_k}(K').\]
If $\bar K_{k+1}\ge c\,e_{k+1}$, the sweep \emph{refutes}. Otherwise: if $\bar K_{k+1}>\bar K_k$ and the angle $c\,e_{k+1}/\bar K_{k+1}$ is smaller than the angle of every member of $\mathcal{L}_k$, put $\mathcal{L}_{k+1}=\mathcal{L}_k\cup\{(\bar K_{k+1},e_{k+1})\}$, and otherwise $\mathcal{L}_{k+1}=\mathcal{L}_k$; let $\Sigma_{k+1}$ be a state family for $\mathcal{L}_{k+1}$, chosen freely, and apply the lookahead rule.

\emph{Lookahead rule.} If the new state family contains a word $s$ with $A(s)<\Vmax$ and $\ell_s(A(s))\ge c\,A(s)$, the sweep \emph{refutes}.

The members of the sets $\mathcal{L}_k$ are the \emph{links} of the sweep; we number them $(K_0,V_0),(K_1,V_1),\dots$ in order of creation and write $\theta_j=cV_j/K_j$.
\end{definition}

A sweep depends on the choice of the state families, and all statements below hold for every choice. The definition is consistent: every state family for $\mathcal{L}_k$ contains the one-letter word of the link $(K_0,c)$, because it is the only nonempty word $s$ with $s\dom(K_0,c)$ (a one-letter word has $A$ equal to the value of its letter, and no other link has value $c$); this word has $A=c$, so the set in the definition of $E_k$ is not empty, $E_k$ is continuous and tends to infinity (the line of this word has positive slope), and $V_{\mathrm c}$ exists whenever $T$ does; a new link has first coordinate $\bar K_{k+1}\ge K_0>c$, value $e_{k+1}\ge c$ and angle greater than $1$ because the sweep did not refute, so $\mathcal{L}_{k+1}$ is a link set. Links are created at strictly increasing values, with strictly decreasing angles. If $c$ is rational and $\Sigma_k=W(\mathcal{L}_k)$ for all $k$, every quantity above is rational and each event is a finite computation. Climb-cross events never come first: whenever $V_{\mathrm c}<\Vmax$, also $V_{\mathrm f}$ exists and $V_{\mathrm f}\le V_{\mathrm c}$ (Remark~\ref{rem:cc} in Appendix~\ref{app:sweep}), so deleting the rule for $V_{\mathrm c}$ changes no sweep. We keep the rule because the proofs below are written for it.

\begin{lemma}[Soundness]\label{lem:sound}
In every sweep at $c$, the nodes $(\bar K_k,e_k)$, in particular the links, and the nodes $\bigl(\min(\ell_s(A(s)),\Kmax),A(s)\bigr)$ for $s\in\Sigma_k$, lie in $\cK_c$. If the sweep refutes, $\cK_c$ contains a node $(\kappa,V)$ with $\kappa\ge cV$.
\end{lemma}

\begin{lemma}\label{lem:zero}
If $c\in I_d$ and $c^{2}-c/(d+1)\le1$, every sweep at $c$ refutes at event~$0$. Such $c$ exist.
\end{lemma}

\begin{proof}
$K_0\ge c^{2}$ is equivalent to $c\,(c-1/(d+1))\le1$. The polynomial $x^{2}-x/(d+1)-1$ is negative at $x=1$ and, since $\sqrt{1+1/d}<\Kmax$, positive at $x=\sqrt{1+1/d}$, where it equals $1/d-x/(d+1)$; so it is nonpositive on the nonempty interval $(1,\rho_d]\subseteq I_d$, where $\rho_d$ is its positive root.
\end{proof}

For a sweep that never refutes, let $V_{\mathrm{reach}}=\Vmax$ if it stops and $V_{\mathrm{reach}}=\sup_ke_k$ if it has infinitely many events, and define its \emph{envelope} $E\colon[c,V_{\mathrm{reach}})\to\mathbb{R}$ by $E(V)=E_k(V)$ for $e_k\le V<e_{k+1}$, where for the last event $k$ of a sweep that stops the range is $e_k\le V<\Vmax$.

\begin{lemma}[The envelope bounds the closure]\label{lem:env}
Consider a sweep at $c$ that never refutes.
\begin{enumerate}[({E}1)]
\item $E(e_k)=\bar K_k$ for every event; $E$ is nondecreasing; $E(V)/V$ is nonincreasing on each interval $[e_k,e_{k+1})$; and $E(V)<cV$ for every $V\in[c,V_{\mathrm{reach}})$.
\item For every $V\in[c,V_{\mathrm{reach}})$ there is a link $(K_j,V_j)$ with $V_j\le V$ and $\theta_j\le cV/E(V)$.
\item For every nonempty word $w$ over the links and every $V$ with $A(w)\le V<V_{\mathrm{reach}}$, $\ell_w(V)\le E(V)$.
\item Every node $(\kappa,V)\in\cK_c$ with $V<V_{\mathrm{reach}}$ satisfies $\kappa\le E(V)<cV$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Runs with infinitely many events]\label{lem:inf}
Consider a sweep at $c$ that never refutes and has infinitely many events. Then it has infinitely many links, their angles decrease to $1$, their values increase to $\Vmax$, and $V_{\mathrm{reach}}=\Vmax$.
\end{lemma}

\begin{lemma}[Runs that stop]\label{lem:stop}
Consider a sweep at $c$ that stops, with links $(K_j,V_j)$, $j<n$. Then $V_0=c$, the values $V_j$ increase strictly and are below $\Vmax$, $1<\theta_j<c$, and the envelope $K=E$ satisfies (K1), (K2), (K3) of Theorem~\ref{thm:dual}. So, by Theorem~\ref{thm:dual}, the level data formed from the links as in that theorem satisfy the potential hypothesis at $c$.
\end{lemma}

The proofs of Lemmas~\ref{lem:sound}, \ref{lem:env}, \ref{lem:inf} and~\ref{lem:stop} are in Appendix~\ref{app:sweep}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(c) By Lemma~\ref{lem:sound}, $\cK_c$ contains a node $(\kappa,V)$ with $\kappa\ge cV$; apply Corollary~\ref{cor:touch}.

(d) Lemma~\ref{lem:stop} gives the potential hypothesis at $c$, and Statement~B gives the rest.

(b) Let $c>\cst$. The sweep does not refute, by (c). Suppose it has infinitely many events. By Lemmas~\ref{lem:inf} and~\ref{lem:sound} its links lie in $\cK_c$ and $K_j/V_j=c/\theta_j\to c$. Let $1<c'<c$ and choose $j$ with $K_j>c'V_j$ and then $\kappa''$ with $c'V_j<\kappa''<K_j$. By Lemma~\ref{lem:closure}(iii) the node $(\kappa'',V_j)$ is derivable at $c'$, so $c'\le\cst$ by Proposition~\ref{prop:cert}. Hence $c\le\cst$, a contradiction. So the sweep has finitely many events and does not refute: it stops.

(a) Let $c<\cst$ and suppose the sweep does not refute. It does not stop, by (d). So it has infinitely many events, and by Lemma~\ref{lem:inf} and (E4) every node $(\kappa,V)\in\cK_c$ with $V<\Vmax$ has $\kappa<cV$. Choose $c_2$ with $c<c_2<\cst$; then $c_2\in I_d$ by Statement~C. Consider a sweep at $c_2$. It does not stop, by (d). If it refutes, $\cK_{c_2}$ contains a node $(\kappa,V)$ with $\kappa\ge c_2V>cV$ (Lemma~\ref{lem:sound}). If it has infinitely many events without refuting, its links lie in $\cK_{c_2}$ and $K_j/V_j\to c_2>c$ (Lemma~\ref{lem:inf}), so again $\cK_{c_2}$ contains a node $(\kappa,V)$ with $\kappa>cV$. Choose $\kappa''$ with $cV<\kappa''<\kappa$. By Lemma~\ref{lem:closure}(iii), applied with $c_2$ and $c$ in the roles of $c$ and $c'$, the node $(\kappa'',V)$ is derivable at $c$ and so lies in $\cK_c$. Since $\kappa''\le\Kmax$, we get $V<\kappa''/c\le\Vmax$, so $\kappa''<cV$ by (E4), a contradiction. Hence the sweep refutes; a verdict is reached at an event, so after finitely many events.

\emph{Consequences.} By (a) and (b) a sweep at $c\in I_d\setminus\{\cst\}$ halts. Let $\Lambda$ be the set of all $c\in I_d$ at which a sweep refutes. By Lemma~\ref{lem:zero}, $\Lambda$ contains the interval $(1,\rho_d]$, where $\rho_d=\bigl(1/(d+1)+\sqrt{1/(d+1)^{2}+4}\bigr)/2$ is the positive root of $x^{2}-x/(d+1)-1$; so by (c) $\cst\ge\sup\Lambda\ge\rho_d>1$ (for example $\rho_1>1.2807$, $\rho_2>1.1804$ and $\rho_3>1.1327$). By Statement~C, $\cst\le\sqrt{1+1/d}=\sup I_d$, so every $c$ with $1<c<\cst$ lies in $I_d$, and in $\Lambda$ by (a). Hence $\sup\Lambda=\cst$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:comp}]
(a) The bounds $1<\cst\le\sqrt{1+1/d}$ were shown above. For a rational $t>1$, a verdict ``$t\le\cst$'' or ``$t\ge\cst$'' is obtained as follows: if $t^{2}\ge1+1/d$, the verdict is $t\ge\cst$ by Statement~C; otherwise $t\in I_d$, and the sweep at $t$ with $\Sigma_k=W(\mathcal{L}_k)$ is a computation in rational arithmetic which, if $t\ne\cst$, halts, with $t\le\cst$ if it refutes and $t\ge\cst$ if it stops (Theorem~\ref{thm:main}); a verdict reached at $t=\cst$ is correct as well, by (c) and (d). Start with the interval $[1,1+1/d]$, which contains $\cst$. Given a rational interval $[x,y]$ containing $\cst$, run the procedure at the two points $t_1=(2x+y)/3$ and $t_2=(x+2y)/3$ in parallel, one event of each in turn. At least one of the two is different from $\cst$, so a verdict is reached at some $t_i$, and it replaces $[x,y]$ by $[t_i,y]$ or $[x,t_i]$, of length at most $2(y-x)/3$. Repeating this step computes $\cst$ to every prescribed accuracy.

(b) Let $1<c'<\cst$ and choose $c$ with $c'<c<\cst$; then $c\in I_d$. A sweep at $c$ refutes by Theorem~\ref{thm:main}(a), and (c) gives a strict normal-form proof at $c'$.
\end{proof}

\section{Dimensions one, two and three}\label{sec:three}

\paragraph{The staircase recursion} \cite[Section~7.2]{P}. For real $c>1$ put $\Psi_0=c$, $r_0=c(1+d)/(c(1+d)-1)$, $g_0=\Psi_0/r_0$, $S_{-1}=1$ and $S_0=S_{-1}/(cg_0)+1/\Psi_0$, and for $h\ge0$, with $n_h=1+(h+2)d$,
\[\Psi_{h+1}=c\,g_h\Psi_h,\qquad r_{h+1}=\max\Bigl(\frac{n_h}{n_h-S_h/c},\ \frac{c\,g_h+n_h+(r_h/c)S_{h-1}}{n_h}\Bigr),\qquad g_{h+1}=\frac{\Psi_{h+1}}{r_{h+1}},\]
and $S_{h+1}=S_h/(cg_{h+1})+1/\Psi_{h+1}$. Level~$0$ exists; level $h+1$ \emph{exists} if level $h$ exists, $n_h>S_h/c$, $r_{h+1}\le1+1/d$ and $r_{h+1}>c\Psi_h$. The recursion \emph{refutes} at $c$ if some existing level $h$ has $cg_h<1$, and $\cstair(d)$ is the supremum of the $c\in[1+1/(4d),1+1/d]$ at which it refutes \cite[Definition~13]{P}.

\begin{proof}[Proof of Theorem~\ref{thm:three}]
\emph{Lower ends.} For each $d\in\{1,2,3\}$ and $c$ equal to the stated lower end, a derivation at $c$ ending in a node $(\kappa,V)$ with $cV<\kappa$ was computed and verified (see Computations). In these lists the first coordinate of an entry of type (Chain) is stored as a rational number not larger than $\min(\ell_w(V),\Kmax)$, which is rule (Chain) followed by rule (Down). By Proposition~\ref{prop:cert}, $c\le\cst$.

\emph{Upper ends.} For each $d$ and $c$ equal to the stated upper end, rational level data and a finite set $S$ of states satisfying the hypotheses of Proposition~\ref{prop:finite} at $c$ were computed and verified. By Proposition~\ref{prop:finite} and Statement~B, $\cst\le c$.

\emph{Staircase.} For each $d$ the interval $[s_d,1+1/d]$ was covered by finitely many closed subintervals, and on each of them the recursion was evaluated in interval arithmetic with $c$ ranging over the subinterval: every comparison in the existence tests and in the test $cg_h<1$ is either decided by the enclosures, or, for an existence test, both outcomes are followed. On every subinterval and every branch the recursion ends at a level that does not exist, and no earlier level has $cg_h<1$. Hence the recursion refutes at no $c\in[s_d,1+1/d]$. Since $s_d\ge1+1/(4d)$, every $c$ at which it refutes in the range of the definition is below $s_d$, so $\cstair(d)\le s_d$. The differences between the lower ends and the numbers $s_d$ are $2.03841\cdot10^{-11}$, $10^{-14}$ and $10^{-19}$.
\end{proof}

\begin{question}
Is $\cst$ an algebraic number? Is there a closed form for $c^{*}_{1}$?
\end{question}

\begin{question}
Bound the number of events of a sweep at $c$ in terms of $|c-\cst|$. Does a sweep at $c=\cst$ halt, and does a strict normal-form proof exist at exponent $\cst$?
\end{question}

\appendix

\section{Proofs for Section~\ref{sec:nodes}}\label{app:nodes}

\begin{proof}[Proof of Lemma~\ref{lem:word}]
(a) By induction on $m$ from the recursion. For $m=1$, $A(q_0)=\max(V_0,\theta_0)=V_0$ because $\theta_0\le V_0$, and $D(q_0)=1/V_0+1/\theta_0$. For the step, $A(q_0{::}w')=\max(V_0,\theta_0A(w'))$ and $D(q_0{::}w')=1/V_0+D(w')/\theta_0$, and the formulas for the tail $w'$ are multiplied, respectively divided, by $\theta_0$.

(b) $A(q{::}w)D(q{::}w)\ge\theta_qA(w)\cdot D(w)/\theta_q=A(w)D(w)$, and $A(\emptyset)D(\emptyset)=1$.

(c) In the recursion, $\max(V_q,\theta_qA)$ is nondecreasing in $V_q$, $\theta_q$ and $A$, and $1/V_q+D/\theta_q$ is nonincreasing in $V_q$ and $\theta_q$ and nondecreasing in $D$ (all quantities are positive). Induction from the last letter gives the claim.

(d) Write $\ell(V;D,m)=(md+VD)/(1+md)$. It is nondecreasing in $D$ for $V>0$, and its derivative in $m$ has the sign of $d(1-VD)$, so it is nonincreasing in $m\ge0$ when $VD\ge1$. For $V\ge A(w)$ we have $VD(w)\ge A(w)D(w)\ge1$ by (b), so
$\ell_s(V)=\ell(V;D(s),|s|)\ge\ell(V;D(w),|s|)\ge\ell(V;D(w),|w|)=\ell_w(V)$. For the second claim, $g_s(\kappa)-1=D(s)\kappa/(c(1+(|s|+1)d))$ is nondecreasing in $D(s)$ and nonincreasing in $|s|$ for $\kappa\ge0$.

(e) By (a), $A(w)\ge V_i\prod_{j<i}\theta_j\ge V_i$, and $A(q_0{::}w')\ge\theta_0A(w')\ge A(w')$. If all $\theta_i\ge\theta_{\min}$ and $V_{m-1}\ge c$, the term $l=m-1$ of (a) gives $A(w)\ge c\,\theta_{\min}^{\,m-1}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:chain}]
We use (A1)--(A6) at $(c,d)$; $c\ge1$ and $d\ge1$ hold.

(iii) For a node $(\kappa,V)$ that holds and $1<\kappa'\le\kappa$, (A6) with $\varepsilon'=d(\kappa'-1)\le d(\kappa-1)$ gives $\SC(\kappa',d(\kappa'-1),V)$.

(iv) Apply (A5) with $\varepsilon=d(\kappa-1)\le1$; its hypotheses $\kappa>1$, $V\ge1$ and $cV<\kappa$ hold.

(i) Put $\varepsilon=d/(d+1)=d(\kappa_{\mathrm s}-1)$. By (A1), $\SC(1,\varepsilon,1)$ and $\TC(c,c)$ hold. Apply (A4) with $\kappa=\kappa_{\mathrm s}$, $u=1$, $\kappa'=\kappa_{\mathrm s}+\varepsilon-1=1$, $W=1$, $\alpha=c$ and $V_T=c$: the hypotheses are $0\le\varepsilon\le1\le u$, $\kappa'\ge1$, $c\max(1,1)\le c$ and $uV_T=c\ge1$. This gives $\SC(\kappa_{\mathrm s},\varepsilon,c)$, and (A2) gives $\SC(\kappa_{\mathrm s},\varepsilon,V)$ for $V\ge c$. Finally $(\kappa_{\mathrm s},V)$ is a node by \eqref{eq:range}.

(ii) Let $w=(q_0,\dots,q_{m-1})$, $m\ge1$, and $V\ge A(w)$. Put
\[W_l=\frac{V}{\prod_{i<l}\theta_i}\quad(0\le l\le m),\qquad u_l=\frac{W_l}{V_l}\quad(0\le l<m),\qquad p=W_m.\]
By Lemma~\ref{lem:word}(a), $V\ge A(w)$ says exactly that $u_l\ge1$ for all $l<m$, and $V\,D(w)=\sum_{l<m}u_l+p$. Also $W_{l+1}=W_l/\theta_l=u_l\kappa_l/c$, so $p=u_{m-1}\kappa_{m-1}/c\ge1$, because $\kappa_{m-1}\ge c$.

Fix $\varepsilon\in[0,1]$ and define $\pi_m=p$ and $\pi_l=\pi_{l+1}-\varepsilon+u_l$ for $l=m-1,\dots,0$. Since $u_l\ge1\ge\varepsilon$, we have $\pi_l\ge\pi_{l+1}$, hence $\pi_l\ge p\ge1$ for all $l$. We claim $\SC(\pi_l,\varepsilon,W_l)$ for $0\le l\le m$. For $l=m$ this is (A1), since $\max(1,p)=p=W_m$. Suppose $\SC(\pi_{l+1},\varepsilon,W_{l+1})$. The letter $q_l$ holds, that is, $\SC(\kappa_l,d(\kappa_l-1),V_l)$ with $\kappa_l\ge1$ and $0<d(\kappa_l-1)\le1$; so (A3) with $\alpha=\kappa_l$ gives $\TC(\kappa_l,V_l)$. Apply (A4) with $\kappa=\pi_l$, $\kappa'=\pi_{l+1}=\pi_l+\varepsilon-u_l\ge1$, $u=u_l\ge1$, $W=W_{l+1}$, $\alpha=\kappa_l$, $V_T=V_l$: we have $cW_{l+1}=\kappa_lu_l$ and $cu_l\le\kappa_lu_l$, so $c\max(u,W)\le\alpha u$, and $uV_T=W_l\ge V_l\ge1$. The conclusion is $\SC(\pi_l,\varepsilon,W_l)$. So $\SC(\pi_0,\varepsilon,V)$ holds, where $\pi_0=p+\sum_{l<m}u_l-m\varepsilon=V\,D(w)-m\varepsilon$.

Put $\lambda=\ell_w(V)$, so that $(1+md)\lambda=md+V\,D(w)$. Since $V\,D(w)\ge m+1$, we have $\lambda>1$. If $\lambda\le\Kmax$, take $\varepsilon=d(\lambda-1)\in(0,1]$: then $\pi_0=V\,D(w)-md(\lambda-1)=\lambda$, so $\SC(\lambda,d(\lambda-1),V)$, which says that the node $(\lambda,V)$ holds. If $\lambda>\Kmax$, take $\varepsilon=1$: then $\pi_0=V\,D(w)-m=(1+md)\lambda-m(d+1)$, which is increasing in $\lambda$ and equals $\Kmax$ at $\lambda=\Kmax$; so $\pi_0>\Kmax$, and (A6) gives $\SC(\Kmax,1,V)$, which says that the node $(\Kmax,V)$ holds, because $d(\Kmax-1)=1$. In both cases $V\ge A(w)\ge V_0\ge1$, so the pair is a node.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:closure}]
The closure is the least set of nodes closed under the four rules of Definition~\ref{def:deriv}; so every set of nodes that is closed under these rules contains $\cK_c$.

(i) Let $\mathcal{S}$ be the set of $(\kappa,V)\in\cK_c$ such that $(\kappa,V')\in\cK_c$ for all $V'\ge V$. It contains the nodes of (Start) and is closed under (Down) and under limits. For (Chain), let $w$ be a word over $\mathcal{S}$, $V\ge A(w)$ and $V'\ge V$. Then $\bigl(\min(\ell_w(V'),\Kmax),V'\bigr)\in\cK_c$ by (Chain), and $\ell_w(V')\ge\ell_w(V)$, so $\bigl(\min(\ell_w(V),\Kmax),V'\bigr)\in\cK_c$ by (Down) or by equality. Hence $\cK_c\subseteq\mathcal{S}$.

(ii) Let $q=(\kappa,V)$ be a letter in $\cK_c$ with $cA(t)\le\kappa$. Its angle is $\theta=cV/\kappa$, and $\theta A(t)\le V$, so $A(q{::}t)=V$. Further $V\,D(q{::}t)=1+D(t)\kappa/c$ and $|q{::}t|=|t|+1$, so
\[\ell_{q::t}(V)=\frac{(|t|+1)d+1+D(t)\kappa/c}{1+(|t|+1)d}=g_t(\kappa).\]
By (Chain), $\bigl(\min(g_t(\kappa),\Kmax),V\bigr)\in\cK_c$. Now put $K^{(0)}=K$ and $K^{(i+1)}=\min(g_t(K^{(i)}),\Kmax)$. By induction every $(K^{(i)},V)$ lies in $\cK_c$, and $K\le K^{(i)}\le K^{(i+1)}\le\min(F_t,\Kmax)$: indeed, for $\kappa<F_t$ we have $\kappa<g_t(\kappa)$, and $g_t(\kappa)\le F_t$ when $F_t$ is finite, while $K^{(i)}=F_t$ or $K^{(i)}=\Kmax$ makes the sequence constant. The limit $K^{\infty}$ satisfies $K^{\infty}=\min(g_t(K^{\infty}),\Kmax)$, so $K^{\infty}=\Kmax$ or $K^{\infty}=F_t$; together with $K^{\infty}\le\min(F_t,\Kmax)$ this gives $K^{\infty}=\min(F_t,\Kmax)$. The limit rule puts $(K^{\infty},V)$ in $\cK_c$.

(iii) Let $\mathcal{S}$ be the set of nodes $(\kappa,V)$ such that $(\kappa'',V)$ is derivable at $c'$ for every $\kappa''$ with $1<\kappa''<\kappa$. A node $(\kappa_{\mathrm s},V)$ with $V\ge c$ is of type (Start) at $c'$ as well, since $c'<c$, and rule (Down) at $c'$ gives every smaller first coordinate; so $\mathcal{S}$ contains the nodes of (Start) at $c$. It is closed under (Down), and under limits because $\kappa''<\lim\kappa_i$ implies $\kappa''<\kappa_i$ for some $i$. For (Chain), let $w=(q_0,\dots,q_{m-1})$ be a word at $c$ with letters $(\kappa_i,V_i)\in\mathcal{S}$, $\kappa_i\ge c$, and let $V\ge A(w)$. Put $\lambda=c'/c<1$. The pairs $q_i'=(\lambda\kappa_i,V_i)$ satisfy $1<c'\le\lambda\kappa_i<\kappa_i$; so they are nodes, they are derivable at $c'$ because $q_i\in\mathcal{S}$, and they are letters at $c'$. The angle of $q_i'$ at $c'$ is $c'V_i/(\lambda\kappa_i)=cV_i/\kappa_i$, the angle of $q_i$ at $c$. Hence the word $w'=(q_0',\dots,q_{m-1}')$ at $c'$ has the same $A$, $D$ and $\ell$ as $w$ at $c$, and rule (Chain) at $c'$ shows that $\bigl(\min(\ell_w(V),\Kmax),V\bigr)$ is derivable at $c'$, and by (Down) so is every node with the same $V$ and a smaller first coordinate above $1$. A derivation of such a node is obtained by concatenating finitely many derivations. So $\mathcal{S}$ is closed under the rules, and $\cK_c\subseteq\mathcal{S}$.
\end{proof}

\section{Proofs for Section~\ref{sec:pot}}\label{app:pot}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
From $1\le\theta_j\le c$ we get $V_j\le K_j\le cV_j<\Kmax$ and $K_j\ge c$, so $(K_j,V_j)$ is a letter. Number the levels $0,\dots,n-1$ and $N=n$, with $P_0=0$, $P_j=V_j$ for $1\le j<n$, $P_N=\Vmax$ and $\theta_N=1$. The conditions $1\le\theta_j\le c$ and $P_j\ge0$ hold. We have $v_0=\max(c,0)=V_0$, $v_j=V_j$ for $1\le j<n$, and $v_N=\Vmax$ because $\Vmax>c$. So for a word $w$ over the levels $0,\dots,n-1$ the state $\sigma(w)=(A,L,D,m)$ has $A=A(w)$, $D=D(w)$ and $m=|w|$ in the sense of Definition~\ref{def:node} for the letters $(K_j,V_j)$, and then $Q_2(\sigma(w))=A(1+md)/(AD+md)=A/\ell_w(A)$.

All $\theta_j\ge1$, so for every word $A(p{::}u)\ge A(u)$ and $A(p{::}u)\ge v_p$; in particular a word containing the level $N$ has $A\ge\Vmax$. Let $w=p{::}w'$ be a nonempty word with state $(A,L,D,m)$; thus $A=\max(v_p,L)$, $L=\theta_pA(w')$ and $A\ge c>0$, $Q(\sigma(w))\ge Q_2(\sigma(w))>0$. By Lemma~\ref{lem:one} it suffices to find a level $j$ with $P_j\le A$ and $\theta_j\le cQ(\sigma(w))$.

\emph{Case 1: $A<\Vmax$.} Then $w$ avoids $N$. Let $j<n$ be the largest index with $V_j\le A$; it exists because $V_0=c\le A$, and $A\in[V_j,V_{j+1})$. By (K3) and (K2), $\ell_w(A)/A\le K(A)/A\le K_j/V_j$, so $\theta_j=cV_j/K_j\le cA/\ell_w(A)=cQ_2(\sigma(w))$; and $P_j\le V_j\le A$.

\emph{Case 2: $A\ge\Vmax$ and $L\ge\Vmax$.} The function $Q_1=(1/(Ld)+1/A)^{-1}$ is nondecreasing in $A$ and $L$, so $Q_1(\sigma(w))\ge\Vmax d/(d+1)=1/c$. The level $N$ has $P_N=\Vmax\le A$ and $\theta_N=1\le cQ_1(\sigma(w))$.

\emph{Case 3: $A\ge\Vmax>L$.} Then $A=v_p\ge\Vmax$, which forces $p=N$ and $A=\Vmax$, since $v_j<\Vmax$ for $j<n$. Also $A(w')=L<\Vmax$, so $w'$ avoids $N$. As $\theta_N=1$ and $v_N=\Vmax$, we have $D=1/\Vmax+D(w')$ and $m=|w'|+1$, hence, with $\ell_\emptyset(V)=V$,
\[\Vmax D+md=md+1+\Vmax D(w')=(d+1)+\bigl(1+(m-1)d\bigr)\ell_{w'}(\Vmax).\]
If $w'$ is empty, $\ell_{w'}(\Vmax)=\Vmax\le c\Vmax$. Otherwise $\ell_{w'}(V)/V$ is nonincreasing and $A(w')<\Vmax$, so by (K3) and (K1)
\[\frac{\ell_{w'}(\Vmax)}{\Vmax}\le\frac{\ell_{w'}(A(w'))}{A(w')}\le\frac{K(A(w'))}{A(w')}\le c.\]
Since $d+1=d\cdot c\Vmax$, the quantity $\Vmax D+md$ is at most $(d+1+(m-1)d)\,c\Vmax=(1+md)\,c\Vmax$. So $Q_2(\sigma(w))=\Vmax(1+md)/(\Vmax D+md)\ge1/c$, and the level $N$ has $P_N=\Vmax=A$ and $\theta_N=1\le cQ_2(\sigma(w))$.

The three cases cover all nonempty words. The last sentence of the theorem is Statement~B.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
We first record four facts. (1) For a nonempty word $w=p{::}w'$ the state $\sigma(w)=(A,L,D,m)$ has $0<L\le A$ and $D>0$: indeed $L=\theta_pA(w')$ and $A=\max(v_p,L)$, and the first and third coordinates of $\sigma(w')$ are positive by induction. Moreover $AD\ge1$, by the computation of Lemma~\ref{lem:word}(b). (2) $Q_1=ALd/(A+Ld)$ is nondecreasing in $A>0$ and $L\ge0$; so if $s\preceq t$, $A_s>0$ and $s$ is done, then $t$ is done. (3) If $s\preceq t$, then $\prep_p(s)\preceq\prep_p(t)$, because $\theta_p\ge1$ and $v_p>0$. (4) If $w'$ is nonempty and $\sigma(w')$ is done, then $\sigma(p{::}w')$ is done: its first two coordinates are $\max(v_p,\theta_pA)\ge A$ and $\theta_pA\ge A\ge L$, where $(A,L,\cdot,\cdot)=\sigma(w')$, and (2) applies.

\emph{Claim: for every nonempty word $w$, the state $\sigma(w)$ is done or satisfies $s\preceq\sigma(w)$ for some $s\in S$.} For $w=(p)$ this is the hypothesis for $t=\sigma(\emptyset)$. Let $w=p{::}w'$ with $w'$ nonempty. If $\sigma(w')$ is done, so is $\sigma(w)$ by (4). Otherwise $s\preceq\sigma(w')$ for some $s\in S$, so $\prep_p(s)\preceq\sigma(w)$ by (3). By hypothesis $\prep_p(s)$ is done, and then $\sigma(w)$ is done by (2), the first coordinate of $\prep_p(s)$ being at least $v_p>0$; or $s'\preceq\prep_p(s)\preceq\sigma(w)$ for some $s'\in S$.

Now let $w$ be nonempty and $\sigma=\sigma(w)$. By (1), $A_\sigma>0$ and $Q(\sigma)\ge Q_2(\sigma)>0$. If $\sigma$ is done, the level $0$ has $P_0=0\le A_\sigma$ and $\theta_0\le cQ_1(\sigma)\le cQ(\sigma)$, and Lemma~\ref{lem:one} gives the convexity condition. Otherwise $s\preceq\sigma$ for some $s\in S$. Since $A_s>0$ and $D_s>0$ we have $Q(s)\ge Q_2(s)>0$, so by Lemma~\ref{lem:one} some level $j$ has $P_j\le A_s$ and $\theta_j\le cQ(s)$. We show $Q(\sigma)\ge Q(s)$. For $Q_1$ this is (2). The function $Q_2(A,D,m)=A(1+md)/(AD+md)$ is nondecreasing in $A>0$, nonincreasing in $D>0$, and its derivative in $m$ is $Ad(AD-1)/(AD+md)^{2}$, which is nonnegative when $AD\ge1$. Since $A_\sigma D_\sigma\ge1$ by (1),
\[Q_2(A_\sigma,D_\sigma,m_\sigma)\ge Q_2(A_\sigma,D_\sigma,m_s)\ge Q_2(A_s,D_\sigma,m_s)\ge Q_2(A_s,D_s,m_s).\]
Hence $P_j\le A_s\le A_\sigma$ and $\theta_j\le cQ(s)\le cQ(\sigma)$, and Lemma~\ref{lem:one} gives the convexity condition for $\sigma$.
\end{proof}

\section{Proofs for Section~\ref{sec:sweep}}\label{app:sweep}

\begin{proof}[Proof of Lemma~\ref{lem:sound}]
By induction on $k$. \emph{Event $0$.} The node $(\kappa_{\mathrm s},c)$ is of type (Start), $\kappa_{\mathrm s}\ge c$, $cA(\emptyset)=c\le\kappa_{\mathrm s}<K_0=F_\emptyset$, and $K_0\le\Kmax$; so $(K_0,c)\in\cK_c$ by Lemma~\ref{lem:closure}(ii) with $t=\emptyset$. \emph{Event $k+1$.} By induction the links in $\mathcal{L}_k$ are letters in $\cK_c$. The node $(\bar K_k,e_{k+1})$ lies in $\cK_c$ by Lemma~\ref{lem:closure}(i), and for $s\in\Sigma_k$ with $A(s)\le e_{k+1}$ the node $\bigl(\min(\ell_s(e_{k+1}),\Kmax),e_{k+1}\bigr)$ lies in $\cK_c$ by rule (Chain). So $(K',e_{k+1})\in\cK_c$, and $K'\ge\bar K_k\ge K_0>c$. Each step of the sequence defining $\Climb_{\Sigma_k}(K')$ that increases the value replaces $K^{(i)}$ by $\min(F_t,\Kmax)$ for a word $t$ over the links, or $t=\emptyset$, with $cA(t)\le K^{(i)}<F_t$; by Lemma~\ref{lem:closure}(ii) the new node lies in $\cK_c$. So $(\bar K_{k+1},e_{k+1})\in\cK_c$. \emph{State families.} A word $s\in\Sigma_k$ is a word over letters in $\cK_c$, and rule (Chain) at $V=A(s)$ gives the node $\bigl(\min(\ell_s(A(s)),\Kmax),A(s)\bigr)$.

If the sweep refutes at an event, $(\bar K_k,e_k)\in\cK_c$ has $\bar K_k\ge c\,e_k$. If it refutes by the lookahead rule, the node $\bigl(\min(\ell_s(A(s)),\Kmax),A(s)\bigr)$ has first coordinate at least $cA(s)$, because $\ell_s(A(s))\ge cA(s)$ and $\Kmax=c\Vmax>cA(s)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:env}]
Since the sweep never refutes, $\bar K_k<c\,e_k<c\Vmax=\Kmax$ at every event, so the minimum with $\Kmax$ in the definition of $K'$ is never attained, every link has angle greater than $1$, and by Lemma~\ref{lem:word}(e) every word $w$ over the links has $A(w)\ge V_j$ for each of its letters $(K_j,V_j)$.

(E1) \emph{$E_k(e_k)=\bar K_k$.} We must show $\ell_s(e_k)\le\bar K_k$ for every $s\in\Sigma_k$ with $A(s)\le e_k$. Let $k\ge1$ and write $\mathcal{L}_k=\mathcal{L}_{k-1}$ or $\mathcal{L}_k=\mathcal{L}_{k-1}\cup\{j\}$ with the new link $j=(\bar K_k,e_k)$. If $s$ is a word over $\mathcal{L}_{k-1}$, then $s\in W(\mathcal{L}_{k-1})$, so some $s'\in\Sigma_{k-1}$ has $s'\dom s$; then $A(s')\le e_k$ and $\ell_s(e_k)\le\ell_{s'}(e_k)\le K'\le\bar K_k$ by Lemma~\ref{lem:word}(d) and the definition of $K'$ at event $k$. Otherwise $s$ contains $j$. By Lemma~\ref{lem:word}(a) and since all angles exceed $1$, a letter $j$ at a position $l\ge1$ gives $A(s)>e_k$; so $s=j{::}t$, and $A(s)=\max(e_k,\theta_jA(t))\le e_k$ forces $cA(t)\le\bar K_k$, and then $t$ does not contain $j$ (else $A(t)\ge e_k>e_k/\theta_j$). By the computation in the proof of Lemma~\ref{lem:closure}(ii), $\ell_s(e_k)=g_t(\bar K_k)$. If $t$ is empty put $t'=\emptyset$; otherwise $t\in W(\mathcal{L}_{k-1})$ and we choose $t'\in\Sigma_{k-1}$ with $t'\dom t$. Then $cA(t')\le\bar K_k$, and $\bar K_k=\Climb_{\Sigma_{k-1}}(K')$ is a value at which the defining sequence is constant, so $\min(F_{t'},\Kmax)\le\bar K_k$; as $\bar K_k<\Kmax$, $F_{t'}\le\bar K_k$ and therefore $g_{t'}(\bar K_k)\le\bar K_k$. By Lemma~\ref{lem:word}(d), $g_t(\bar K_k)\le g_{t'}(\bar K_k)\le\bar K_k$. For $k=0$ the same argument applies with $j=(K_0,c)$, $t=t'=\emptyset$ and $F_\emptyset=K_0$.

\emph{Monotonicity.} On $[e_k,e_{k+1})$, $E=E_k$ is the maximum of a constant and finitely many increasing affine functions with nonnegative intercepts; so $E$ is nondecreasing and $E(V)/V$ is nonincreasing there. At event $k+1$, $E(e_{k+1})=\bar K_{k+1}\ge K'\ge E_k(e_{k+1})$, so $E$ is nondecreasing on $[c,V_{\mathrm{reach}})$. Finally, for $e_k\le V<e_{k+1}$, $E(V)/V\le E(e_k)/e_k=\bar K_k/e_k<c$.

(E2) Let $e_k\le V<e_{k+1}$ and let $r$ be the least index with $\bar K_r=\bar K_k$; thus $r=0$ or $\bar K_r>\bar K_{r-1}$. By the rule for links, at event $r$ the pair $(\bar K_r,e_r)$ became a link, or some earlier link has angle at most $c\,e_r/\bar K_r$; in both cases there is a link $(K_j,V_j)$ with $V_j\le e_r\le V$ and $\theta_j\le c\,e_r/\bar K_r$. By (E1), $cV/E(V)\ge c\,e_k/\bar K_k\ge c\,e_r/\bar K_r$.

(E3) Let $e_k\le V<e_{k+1}$ (or $e_k\le V<\Vmax$ for the last event of a sweep that stops) and let $w$ be a nonempty word over the links with $A(w)\le V$. Its letters have values at most $A(w)\le V$, so they belong to $\mathcal{L}_k$, and $A(w)<\Vmax$; thus $w\in W(\mathcal{L}_k)$ and some $s\in\Sigma_k$ has $s\dom w$. If $A(s)>e_k$, then $V_{\mathrm f}$ exists at event $k+1$ and $e_{k+1}\le V_{\mathrm f}\le A(s)\le V$, which contradicts the choice of $k$ (and, for a sweep that stops, the stopping rule, since $V<\Vmax$). So $A(s)\le e_k$, and $\ell_w(V)\le\ell_s(V)\le E_k(V)$ by Lemma~\ref{lem:word}(d).

(E4) Let $\mathcal{S}$ be the set of nodes $(\kappa,V)$ with $V\ge c$ and either $V\ge V_{\mathrm{reach}}$ or $\kappa\le E(V)$. By the remark at the beginning of the proof of Lemma~\ref{lem:closure} it suffices to show that $\mathcal{S}$ is closed under the rules; then $\cK_c\subseteq\mathcal{S}$, and (E1) gives $E(V)<cV$. \emph{Start:} for $c\le V<V_{\mathrm{reach}}$, $\kappa_{\mathrm s}<K_0=E(c)\le E(V)$. \emph{Rule (Down)} and \emph{limits} are clear. \emph{Rule (Chain):} let $w=(q_0,\dots,q_{m-1})$ be a word with letters in $\mathcal{S}$ and let $V\ge A(w)$; then $V\ge V_0\ge c$, and we may assume $V<V_{\mathrm{reach}}$. We show by induction on $i$ that $V_i\le V$ and $\theta_i>1$, where $(\kappa_i,V_i)=q_i$. First $V_0\le A(w)\le V$; and if $V_i\le V<V_{\mathrm{reach}}$, then $q_i\in\mathcal{S}$ gives $\kappa_i\le E(V_i)<cV_i$, so $\theta_i>1$; and if $\theta_0,\dots,\theta_i>1$ then $V_{i+1}\le V_{i+1}\prod_{l\le i}\theta_l\le A(w)\le V$ by Lemma~\ref{lem:word}(a). By (E2), applied at $V_i$, there is a link $j(i)$ with value at most $V_i$ and angle at most $cV_i/E(V_i)\le cV_i/\kappa_i=\theta_i$. Let $\tilde w$ be the word of the links $j(0),\dots,j(m-1)$. By Lemma~\ref{lem:word}(c), $A(\tilde w)\le A(w)\le V$ and $D(\tilde w)\ge D(w)$, so $\ell_w(V)\le\ell_{\tilde w}(V)\le E(V)$ by (E3). Hence $\bigl(\min(\ell_w(V),\Kmax),V\bigr)\in\mathcal{S}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:inf}]
Step~1 shows that the links are infinitely many, Step~2 that their angles tend to $1$, and Step~3 that their values tend to $\Vmax$; Step~3 supposes that the values tend to a limit $V_\infty<\Vmax$ and finds, for a suitable $m$ and a late link $j$, a word $j^{m}$ of $m$ copies of $j$ whose value at its entry point lies above the line $\kappa=cV$, which the lookahead rule does not allow.

\emph{Step 1: there are infinitely many links.} Suppose the set $\mathcal{L}$ of all links is finite. Every $\Sigma_k$ is contained in the finite set $W(\mathcal{L})$. An event value is $V_{\mathrm f}$ or $V_{\mathrm c}$. Values $V_{\mathrm f}$ lie in the finite set $\{A(w):w\in W(\mathcal{L})\}$ and events increase strictly, so finitely many events have $e_{k+1}=V_{\mathrm f}$. At an event with $e_{k+1}=V_{\mathrm c}$, the number $T$ lies in the finite set $\{cA(w):w\in W(\mathcal{L})\}$ and satisfies $E(e_k)<T=E_k(e_{k+1})\le E(e_{k+1})$; as $E$ is nondecreasing along the events, these numbers $T$ increase strictly from one such event to the next, so there are finitely many such events. This contradicts the assumption.

So the links $(K_j,V_j)$, $j=0,1,\dots$, are infinitely many, with $V_j$ strictly increasing to a limit $V_\infty\le\Vmax$ and $\theta_j>1$ strictly decreasing to a limit $\theta_\infty\ge1$; then $K_j=cV_j/\theta_j$ is strictly increasing.

\emph{Step 2: $\theta_\infty=1$.} Suppose $\theta_\infty>1$. Call a link \emph{early} if $V_j\le V_\infty/\theta_\infty$ and \emph{late} otherwise; there are finitely many early links. By Lemma~\ref{lem:word}(e) with $\theta_{\min}=\theta_\infty$, every word over the links with $A\le\Vmax$ has length at most $M=1+\log(\Vmax/c)/\log\theta_\infty$. Let $W_{\mathrm E}$ be the finite set of words, including the empty word, over the early links of length at most $M$.

(i) Let $w=(q_0,\dots,q_{m-1})$ be a nonempty word over the links with $A(w)<V_\infty$. A late letter $q_l$ at a position $l\ge1$ would give $A(w)\ge V_{q_l}\prod_{i<l}\theta_i>(V_\infty/\theta_\infty)\theta_\infty=V_\infty$. So $w\in W_{\mathrm E}$, or $q_0$ is late and the tail of $w$ lies in $W_{\mathrm E}$.

(ii) Consider a link created at an event $k+1$ with $\bar K_{k+1}>K'$. By the definition of $\Climb$ and since $\bar K_{k+1}<\Kmax$, $\bar K_{k+1}=F_t$ for some $t\in\Sigma_k\cup\{\emptyset\}$ with $cA(t)\le\bar K_{k+1}$. The new link $j$ has $K_j=\bar K_{k+1}=cV_j/\theta_j<cV_\infty/\theta_\infty$, so $A(t)<V_\infty/\theta_\infty$; hence $t$ has no late letter (each letter of $t$ has value at most $A(t)$) and $t\in W_{\mathrm E}$. So $K_j$ lies in the finite set $\{F_t:t\in W_{\mathrm E}\}$. As the $K_j$ are distinct, there are finitely many links of this kind.

(iii) Consider a link $j$ created at an event $k+1\ge1$ with $\bar K_{k+1}=K'$. We claim $e_{k+1}=V_{\mathrm f}$. Otherwise $e_{k+1}=V_{\mathrm c}<V_{\mathrm f}$ or $V_{\mathrm f}$ does not exist; then no $s\in\Sigma_k$ has $e_k<A(s)\le e_{k+1}$, so $K'=E_k(e_{k+1})=T$, and the word $t$ with $cA(t)=T$ and $F_t>T$ from the definition of $T$ gives $\Climb_{\Sigma_k}(K')\ge\min(F_t,\Kmax)>T$ (note $T=K'<\Kmax$), a contradiction. So $V_j=e_{k+1}=A(s)$ for a word $s$ over the links created before $j$, and $A(s)=V_j<V_\infty$. By (i), either $s\in W_{\mathrm E}$, or $s=q_0{::}t$ with $q_0$ late and $t\in W_{\mathrm E}$; in the second case $A(s)=\max(V_{q_0},\theta_{q_0}A(t))$ and $V_{q_0}<V_j$, so $V_j=\theta_{q_0}a$ with $a=A(t)$ in the finite set $\{A(t):t\in W_{\mathrm E}\}$. The first case occurs for finitely many links, because the $V_j$ are distinct. If the second case occurred for infinitely many links, one value $a$ would occur for infinitely many of them, with distinct late letters $q_0$ (the products $\theta_{q_0}a$ are distinct); along these links $V_j\to V_\infty$ and $\theta_{q_0}\to\theta_\infty$, so $\theta_\infty a=V_\infty$, and then $V_j=\theta_{q_0}a>\theta_\infty a=V_\infty$, a contradiction.

By (ii) and (iii) there are finitely many links, a contradiction. So $\theta_\infty=1$.

\emph{Step 3: $V_\infty=\Vmax$.} Suppose $V_\infty<\Vmax$; then $\Kmax-cV_\infty>0$. Fix an integer $m\ge1$ with $md(\Kmax-cV_\infty)>V_\infty(c-1)$ and put $\Lambda_m=(m(d+1)+V_\infty)/(1+md)$. Then
\[(1+md)(\Lambda_m-cV_\infty)=md\Bigl(\frac{d+1}{d}-cV_\infty\Bigr)-V_\infty(c-1)>0.\]
For a link $j$ let $j^{m}$ be the word of $m$ copies of $j$. By Lemma~\ref{lem:word}(a), $A(j^{m})=V_j\theta_j^{\,m-1}$ and $D(j^{m})=\sum_{l<m}V_j^{-1}\theta_j^{-l}+\theta_j^{-m}$. As $j\to\infty$ these tend to $V_\infty$ and $m/V_\infty+1$, so $\ell_{j^{m}}(A(j^{m}))\to\Lambda_m>cV_\infty$. Hence for some $j$, $A(j^{m})<\Vmax$ and $\ell_{j^{m}}(A(j^{m}))>cA(j^{m})$. Let $k$ be the event that creates the link $j$. Then $j^{m}\in W(\mathcal{L}_k)$, so some $s\in\Sigma_k$ has $s\dom j^{m}$; thus $A(s)\le A(j^{m})<\Vmax$ and, since $\ell_s(V)/V$ is nonincreasing and by Lemma~\ref{lem:word}(d),
\[\frac{\ell_s(A(s))}{A(s)}\ge\frac{\ell_s(A(j^{m}))}{A(j^{m})}\ge\frac{\ell_{j^{m}}(A(j^{m}))}{A(j^{m})}>c.\]
So the lookahead rule refutes after event $k$, a contradiction. Hence $V_\infty=\Vmax$. Links are created at events, so $\sup_ke_k\ge V_\infty$, and $e_k<\Vmax$; thus $V_{\mathrm{reach}}=\Vmax$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:stop}]
A sweep that stops did not refute and has finitely many events, so Lemma~\ref{lem:env} applies with $V_{\mathrm{reach}}=\Vmax$. The first link is $(K_0,c)$; links are created at strictly increasing event values below $\Vmax$, with angles greater than $1$ that decrease strictly. Since $K_j\ge K_0\ge\Vmax>V_j$, $\theta_j=cV_j/K_j<c$. (K1) is the last part of (E1). (K2): let $V\in[V_j,V_{j+1})$, with $V_n=\Vmax$. By (E2) there is a link $i$ with $V_i\le V$, so $i\le j$, and $\theta_i\le cV/E(V)$; as $\theta_j\le\theta_i$, we get $E(V)/V\le c/\theta_j=K_j/V_j$. (K3) is (E3) at $V=A(w)$. Theorem~\ref{thm:dual} gives the potential hypothesis.
\end{proof}

\begin{remark}[Climb-cross events never come first]\label{rem:cc}
Consider a sweep that has not refuted up to event $k$, and suppose that $T$ and $V_{\mathrm c}$ exist at event $k+1$ with $V_{\mathrm c}<\Vmax$; let $t\in\Sigma_k$ be a word with $T=cA(t)$ and $F_t>T$. The proofs of (E1) and (E2) use only the events up to $k$, so $E_k(e_k)=\bar K_k$, and some link $j\in\mathcal{L}_k$ has $V_j\le e_k$ and $\theta_j\le c\,e_k/\bar K_k$. Since $E_k(V)/V$ is nonincreasing for $V\ge e_k$, $c\,e_k/\bar K_k\le cV_{\mathrm c}/E_k(V_{\mathrm c})=cV_{\mathrm c}/T$. The pair $q=(T,V_{\mathrm c})$ is a letter at $c$, because $c<K_0\le\bar K_k<T\le\Kmax$, and its angle is $cV_{\mathrm c}/T\ge\theta_j$; also $V_j<V_{\mathrm c}$. By Lemma~\ref{lem:word}(c), applied to the words $j{::}t$ and $q{::}t$, we get $A(j{::}t)\le A(q{::}t)$ and $D(j{::}t)\ge D(q{::}t)$, and $A(q{::}t)=\max\bigl(V_{\mathrm c},(cV_{\mathrm c}/T)A(t)\bigr)=V_{\mathrm c}$. So, by the computation in the proof of Lemma~\ref{lem:closure}(ii), $\ell_{j::t}(V_{\mathrm c})\ge\ell_{q::t}(V_{\mathrm c})=g_t(T)>T=E_k(V_{\mathrm c})$. The word $j{::}t$ lies in $W(\mathcal{L}_k)$, so some $s\in\Sigma_k$ has $s\dom j{::}t$, and Lemma~\ref{lem:word}(d) gives $\ell_s(V_{\mathrm c})\ge\ell_{j::t}(V_{\mathrm c})>E_k(V_{\mathrm c})$. By the definition of $E_k$ this forces $A(s)>e_k$, while $A(s)\le A(j{::}t)\le V_{\mathrm c}$. Hence $V_{\mathrm f}$ exists and $V_{\mathrm f}\le V_{\mathrm c}$, so $e_{k+1}=V_{\mathrm f}$. If $V_{\mathrm c}\ge\Vmax$, the event $e_{k+1}$, or the stop, is the same with or without $V_{\mathrm c}$. So a sweep in which the rule for $V_{\mathrm c}$ is deleted makes the same events and reaches the same verdicts. Nothing in the note uses this remark.
\end{remark}

\section*{Computations}

Theorem~\ref{thm:three} rests on nine computations, three for each $d\in\{1,2,3\}$; no other numbered statement rests on a computation.

\emph{Lower ends.} A program plans a derivation in floating point and writes it as a list of nodes whose coordinates are binary rationals; it then verifies the list at the exact decimal $c$ in interval arithmetic with outward rounding (130 decimal digits): for each entry of type (Chain) it checks, on enclosures, that every letter has first coordinate at least $c$, that $V\ge A(w)$ in the form $u_l\ge1$ of the proof of Lemma~\ref{lem:chain}, and that the stored first coordinate is at most the lower end of the enclosure of $\min(\ell_w(V),\Kmax)$; for the last entry it checks $cV<\kappa$ with the upper end of the enclosure of $cV$. The verified lists have $3906$, $2349$ and $2266$ nodes for $d=1,2,3$, their longest words have $36$, $31$ and $37$ letters, and the last node satisfies $cV/\kappa\le0.99582$, $0.99894$ and $0.99976$. Planning the three lists took $4010$, $1500$ and $7111$ seconds; verifying a stored list takes under $5$ seconds.

\emph{Upper ends.} Level data are taken from the links of a floating-point planning run at an exponent slightly below the stated upper end, modeled on Definition~\ref{def:sweep} but with the word length capped at $100000$, $60$ and $100$, strict tests for touching and stopping, and no lookahead rule (the run is used only to choose the levels), and converted to rationals ($30$, $26$ and $25$ levels, level~$0$ included). A program then generates a set $S$ as in Proposition~\ref{prop:finite}, storing each new state with $A$ and $L$ rounded down and $D$ rounded up to multiples of $2^{-160}$, and verifies every hypothesis of the proposition at the exact decimal $c$ in integer and rational arithmetic, deciding the convexity condition by Lemma~\ref{lem:one}. The sets $S$ have $84012$, $70711$ and $236745$ states. The planning sweeps took $1100$, $442$ and $483$ seconds and the three tests $312$, $204$ and $1218$ seconds.

\emph{Staircase.} The covers of $[s_d,1+1/d]$ in the proof of Theorem~\ref{thm:three} use interval arithmetic with outward rounding (80 decimal digits) and have $34$, $44$ and $63$ subintervals; the recursion ends at level $16$, $25$ and $39$ at the latest. Each cover takes under two seconds.

Floating point is used only to plan; every statement used in a proof is verified in exact or interval arithmetic. The running times were measured on one core of a shared Linux virtual machine, those of the covers on a laptop. The programs (Python~3.12 with mpmath~1.3.0; the finite test also uses numpy), the node lists, the level data, the outputs and a file giving the command that reruns each computation are in the folder \texttt{anc/computations} of the source package of this version.

\section*{Status}

This is version~1 (December 2026). No machine-checked formal proof of the results of this note accompanies it; Statements A, B and C are quoted from the Lean library of \cite{P}, which was not re-run. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Task & AI used\\
\hline
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs, programs and text were produced by Anthropic's Claude models working through Claude Code: Claude Opus~5.5 found and proved the results and wrote the programs, and Claude Fable~5.2 wrote the note and reorganized the proofs of Section~\ref{sec:sweep}. Separate Claude runs (Opus~5.5 and Sonnet~5.5) re-derived the proofs from their statements and recomputed certificates, in most cases with separately written programs. An OpenAI model (through Codex) found an overstatement in an earlier form of Theorem~\ref{thm:main}(d), which was corrected. Google's Gemini read a draft; two of its points led to small corrections. These checks are not peer review.

\end{document}